\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Forest domination exponents and their attainment},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000079}\quad Forest exponents\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}

\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000079}{Proofs and People\enspace / \enspace P000079}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Forest domination exponents and their attainment\par}\vspace{4pt}
Let $F$ be a forest and $H$ any graph, each with an edge. We give a polynomial-time linear program for the least $c$ such that $t(F,W)\ge t(H,W)^c$ for all graphons. A maximum-weight forest of $H$ measures the cost of the dependence between neighbouring images. Nested binary labels realize this cost simultaneously at all thresholds.

We characterize when a single nontrivial graphon attains the exponent. For stars the program reduces to vertex deletion, giving an explicit formula for the two-edge path against every graph. We also treat clique blocks meeting at cutvertices and simultaneous profiles.
\begin{center}
\begin{tikzpicture}

\foreach \shift in {0,4.4,8.8}{
\begin{scope}[xshift=\shift cm]
\coordinate (A) at (0,1.5);\coordinate(B) at (-1,0);\coordinate(C) at (1,0);
\draw[main] (A)--(B) node[midway,left] {$3$};
\ifdim\shift pt<8pt \draw[main] (B)--(C) node[midway,below] {$2$};\fi
\ifdim\shift pt<4pt \draw[accent] (C)--(A) node[midway,right] {$1$};\fi
\foreach \i in {A,B,C}{\node[pt] at (\i){};}
\end{scope}}
\node[tag] at (0,-.9){all weights};\node[tag] at (4.4,-.9){threshold 2};\node[tag] at (8.8,-.9){threshold 3};

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}The edge of weight one is redundant. At the three integer thresholds the graph ranks are $2,2,1$, summing to the maximum forest weight $5$.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{What information survives on a forest?}

For the two-edge path, homomorphism density is just the second moment of the degree function. This makes the question of Blekherman, Raymond, Razborov and Wei~\cite[Problem 5]{2506.12151} especially concrete. If one knows this moment, how large can the density of a prescribed graph $H$ be? A graph with a few vertices of high degree behaves quite differently from one with nearly constant degrees. The answer must allow the optimizing example to choose where the exceptional vertices of $H$ go.

A useful perspective comes from the homomorphism \emph{number} exponent of Kopparty and Rossman~\cite{1004.2485}. On a tree one can prescribe consistent distributions on edges and then generate all vertex images, one conditional distribution at a time. Related uses of entropy and tree decompositions occur in query containment~\cite{1906.09727} and in comparisons of two trees~\cite{2305.16542}. Normalizing counts by the order of the host changes the optimization. Here each vertex carries a cost for deviating from the uniform distribution, and each edge carries the mutual information between its ends. The second graph can contain cycles. Adding all of its edge costs would generally count some information twice.

\why{An example of the accounting.}
Imagine that three vertex labels are random binary strings. Insist that the first two share their first three bits, that the last two share their first two bits, and that the outer pair share their first bit. The last condition is automatic. The probability is $2^{-5}$, even though the three lengths sum to six. At each bit position only a spanning forest of the required equalities costs anything. Kruskal's algorithm~\cite{Kruskal} chooses one forest that does the right accounting at every position. This is also why the entropy estimate is sharp.

The proof first gives the general optimization, then asks when equality can occur away from the limiting densities zero and one. The last section reduces stars to vertex deletion. For example, for a two-edge path tested against a star with $d\ge2$ leaves, deleting the centre costs one. Keeping every vertex costs $\min\{(d+1)/3,d/2\}\ge1$. The resulting exponent one agrees with monotonicity of degree moments on $[0,1]$. For joint profiles of stars, see~\cite{2308.06242} and the extension to stars and bicliques in~\cite[Sections~3 and~4]{pnp-P000085}. The height and width of the Sidorenko order on trees are studied in~\cite[Theorem~1.1]{pnp-P000077}.
\section{Forests against arbitrary graphs}

Write $C(F,H)$ for the least $c$ such that $t(F,W)\ge t(H,W)^c$ for every graphon $W$. Testing finite graphs is equivalent by graphon approximation. Throughout the paper both graphs have an edge and we discard isolated vertices unless discussing homomorphism numbers. Write $v_J=|V(J)|$, $e_J=|E(J)|$ and $r_J=v_J-\kappa(J)$, where $\kappa(J)$ counts components.

\href{https://arxiv.org/abs/2506.12151}{Blekherman, Raymond, Razborov and Wei} (BRRW) ask for $C(P_2,H)$ for arbitrary $H$ in Problem~5, where $P_2$ has two edges. Their Theorem~5.1(2) treats graphs with a spanning collection of vertex-disjoint paths of length at least two. We can allow an arbitrary forest on the left and an arbitrary graph on the right. For this class of pairs we can also decide when one graphon realizes the exponent, giving a partial answer to their Problem~1.

The method is closely related to three earlier results.
\href{https://arxiv.org/abs/1004.2485}{Kopparty and Rossman}, Theorems~3.1 and~3.3, use entropy and linear programming for homomorphism \emph{numbers}, with a sharp result for a chordal graph against a series-parallel graph.
\href{https://arxiv.org/abs/1906.09727}{Abo Khamis, Kolaitis, Ngo and Suciu}, Theorems~3.3 and~3.6, prove decidability and give structured witnesses for bag query containment under a simple junction tree hypothesis. We return to their method below.
For homomorphism \emph{densities},
\href{https://arxiv.org/abs/2305.16542}{Behague, Crudele, Noel and Simbaqueba}, Theorem~2.15, characterize the comparison at exponent $e_F/e_H$ for two forests. The additional ingredient for arbitrary $H$ in the next formula is a maximum-weight forest. It measures exactly how much of the dependence between coordinates must be paid for when some edges close cycles.

\subsection{A linear program and sharp witnesses}

For $x_i\ge0$ on $V(H)$ and $y_e\ge0$ on $E(H)$ define
\[
 L_\phi(F)=\sum_{u\in V(F)}x_{\phi(u)}
            +\sum_{uv\in E(F)} y_{\phi(u)\phi(v)}
 \qquad (\phi\colon F\to H).
\]
Edges and vertices are counted with multiplicity. Set
\[
 D=\min_{x,y\ge0}
 \left\{\sum_i x_i+\max_{B\subseteq E(H)\,\text{acyclic}}\sum_{e\in B}y_e
 \ \middle|\ L_\phi(F)\ge1\ \text{for every }\phi\colon F\to H\right\}.
\]

\begin{theorem}\label{thm:forestlp}
For every forest $F$ and graph $H$ as above, $C(F,H)=1/D$. In particular, this exponent is rational and computable in polynomial time.
\end{theorem}

\begin{proof}
A forest with an edge maps to every graph with an edge. The program is feasible by taking $x_i=1$ for all $i$, and $D>0$ since the objective bounds every variable. Introducing an upper bound variable for the maximum gives a rational linear program, so there is a rational optimum.

\paragraph{The entropy bound.}
Let $G$ be an $n$-vertex graph with $t(H,G)>0$. Choose a uniform homomorphism $X\colon H\to G$. Use natural logarithms and set
\[
 \lambda=-\log t(F,G),\qquad
 x_i=\frac{\log n-\mathrm H(X_i)}{\lambda},\qquad
 y_{ij}=\frac{I(X_i;X_j)}{\lambda}.
\]
Here $\mathrm H$ is Shannon entropy and $I$ is mutual information. Root each tree of $F$. Given $\phi\colon F\to H$, sample each root $u$ from the law of $X_{\phi(u)}$. Given a parent's value, sample each child independently from the corresponding conditional law of $X_{\phi(\mathrm{child})}$ given $X_{\phi(\mathrm{parent})}$. This gives a homomorphism with all prescribed vertex and edge marginals. Its entropy is
$v_F\log n-\lambda L_\phi(F)$ by the chain rule, and is at most $\log\operatorname{hom}(F,G)$. Thus every constraint holds.

Conversely, expose $X$ in any rooted spanning forest order of $H$. The entropy of each nonroot, conditioned on everything already exposed, is at most its entropy conditioned on its parent. Hence for every spanning forest $B$,
\[
 -\log t(H,G)=v_H\log n-\mathrm H(X)
 \ge \lambda\left(\sum_i x_i+\sum_{e\in B}y_e\right).
\]
Maximizing gives $t(H,G)\le t(F,G)^D$.

\paragraph{Simultaneous dependence at minimum cost.}
Take a rational optimum and let $Q=2^m$, where $m$ tends to infinity through multiples of all denominators. Give part $i$ mass $c Q^{-x_i}$, with $c=1/(2v_H)$, and leave all remaining mass isolated. Within each part use a uniformly random binary string of length $m\max_e y_e$ as a label. Join points in parts $i,j$ exactly when $ij\in E(H)$ and their labels agree on the first $m y_{ij}$ bits.

For a fixed map $\phi\colon F\to H$, exposing labels from roots towards leaves gives probability $c^{v_F}Q^{-L_\phi(F)}$ that the sampled points lie in the prescribed parts and form a homomorphism. Thus $t(F,W_Q)=O(Q^{-1})$.

For $H$ itself, use the identity map to the parts. At bit $b$, impose equality on the edges
$E_b=\{e: m y_e\ge b\}$. The probability is $2^{-r_b}$, where $r_b$ is the size of a spanning forest of $(V(H),E_b)$. Kruskal's greedy algorithm in decreasing order of $y_e$ selects a maximum-weight forest which contains exactly $r_b$ edges of $E_b$ for every $b$. Consequently
\[
 \sum_b r_b=m\max_{B\,\text{acyclic}}\sum_{e\in B}y_e,
 \qquad t(H,W_Q)\ge c^{v_H} Q^{-D}.
\]
These bounds rule out every exponent below $1/D$.

\paragraph{Computation.}
The maximum-weight forest separates the objective constraints. The minimum of $L_\phi(F)$ is obtained by tree dynamic programming. For a subtree rooted at $u$ mapping to $i$, the minimum cost is
\[
 d(u,i)=x_i+\sum_{w\,\text{child of }u}\min_{j\sim_H i}\bigl(y_{ij}+d(w,j)\bigr).
\]
Minimize at each root and sum over components. Recording the minimizers gives a separating constraint. Polynomial time follows by linear programming with separation, since all coefficients have polynomial bit length and we may bound the objective and each variable by $v_H$.
\end{proof}

\section{Which exponents have a realizing graphon?}

\begin{theorem}\label{thm:forestattain}
For a forest $F$ and arbitrary graph $H$, after deleting isolates, there exists a graphon $W$ with $0<t(H,W)<1$ realizing $C(F,H)$ if and only if
\[
 C(F,H)=\max\left\{\frac{v_F}{v_H},\frac{e_F}{r_H}\right\}.
\]
\end{theorem}

\begin{proof}
Both ratios are witnessed. The indicator of a clique of measure $1/2$ gives densities $2^{-v_J}$, and the union of two disjoint cliques of equal measure gives $2^{-r_J}$. Recall that $r_F=e_F$.

Suppose equality is attained and put $\lambda=-\log t(F,W)>0$. On the unit cube give $X$ density
\[
 f_H(x)=\frac{\prod_{ij\in E(H)}W(x_i,x_j)}{t(H,W)}.
\]
Write $h$ for differential entropy relative to Lebesgue measure, and let
\[
 x_i=-h(X_i)/\lambda,\qquad
 y_{ij}=\bigl(I(X_i;X_j)-\mathbb E\log W(X_i,X_j)\bigr)/\lambda .
\]
The joint and marginal densities are bounded. The expected log weights are finite since $w|\log w|$ is bounded on $[0,1]$. These variables are nonnegative.

Repeat the rooted sampling of the previous proof, and denote its law by $P_\phi$. The relative entropy of $P_\phi$ with respect to the corresponding density $f_F$ is
$\lambda(L_\phi(F)-1)$ by the chain rule. Indeed, the sampled edge marginals are the specified pair laws, so each expected log weight matches the term used in $y$. The sampled law has finite entropy by the conditional entropy chain rule and is supported where the product of the edge weights is positive. Thus the constraints hold, and an active constraint forces $P_\phi$ to equal the law with density $f_F$. For a spanning forest $B$ of $H$ we also have
\[
 -\log t(H,W)
 =-h(X)-\sum_{ij\in E(H)}\mathbb E\log W(X_i,X_j)
 \ge\lambda\left(\sum_i x_i+\sum_{e\in B}y_e\right),
\]
by conditioning on parents and dropping the nonnegative costs of unused edges. Attainment therefore makes $(x,y)$ optimal.

Let $S=\{s:\int W(s,t)\,dt>0\}$. Every vertex marginal under $f_F$ has positive density almost everywhere on $S$. To see this, root its tree at that vertex and integrate from the leaves upwards. Each subtree contributes a positive function on $S$, since almost every point of $S$ has neighbours of positive measure there. The other components contribute positive constants.

Every $i$ with $x_i>0$ occurs in the image of some active constraint, since otherwise we could decrease $x_i$ slightly. Its marginal thus has positive density almost everywhere on $S$. If $x_i=0$, its marginal is uniform and has the same positivity property. If some $y_{ij}=0$, the two marginals are independent and $W(X_i,X_j)=1$ almost surely. This forces $W=1$ almost everywhere on $S\times S$. It vanishes off that square up to null sets, giving the first ratio.

Otherwise, replace every $y_e$ by $y_e+\delta$ for a sufficiently small real $\delta$ of either sign and then divide all variables, including $x$, by $1+e_F\delta$. All constraints still hold. All edge weights remain positive, so a maximum-weight forest has $r_H$ edges. The perturbed objective is
\[
 \frac{D+r_H\delta}{1+e_F\delta}.
\]
Optimality at zero forces $D=r_H/e_F$, giving the second ratio.
\end{proof}

In particular, using BRRW Theorem~5.1(3) for $F=K_2$, attainment is equivalent to a fractional perfect matching in $H$ after isolates are deleted. Indeed $r_H\ge v_H/2$ for a graph without isolates. The triangle already shows that an ordinary perfect matching is unnecessary in the suggestion after BRRW Problem~1.

\section{A version for cliques meeting at cutvertices}

A block graph is built from cliques by gluing successive cliques along one vertex, allowing disjoint components. Write $\mathcal B(F)$ for its maximal cliques. In the next formula give each subset $A\subseteq V(H)$ of size at least two a nonnegative variable $w_A$. Use nonnegative $x_i$ as before, and put
\[
 M_\phi(F)=\sum_{u\in V(F)}x_{\phi(u)}
  +\sum_A w_A\sum_{B\in\mathcal B(F)} (|\phi(B)\cap A|-1)_+,
 \qquad z_+=\max\{z,0\}.
\]

\begin{theorem}\label{thm:blocklp}
If $F$ is a block graph admitting a homomorphism to $H$, then
\[
 \frac{1}{C(F,H)}
 =\min\left\{\sum_i x_i+\sum_A (|A|-1)w_A
   \ \middle|\ M_\phi(F)\ge1\text{ for all }\phi\colon F\to H\right\}.
\]
\end{theorem}

\begin{proof}
Take the finite host, uniform $X$, and $\lambda$ from Theorem~\ref{thm:forestlp}.
Apply \href{https://arxiv.org/pdf/1906.09727\#page=10}{Abo Khamis, Kolaitis, Ngo and Suciu, Lemma~3.13} to the entropy polymatroid $h(S)=\mathrm H(X_S)$. Their normal polymatroid has the form
\[
 h'(S)=\sum_{A\cap S\ne\varnothing} a_A,\qquad a_A\ge0,
\]
including singleton sets $A$. It satisfies $h'\le h$ on all sets, with equality on singletons and on $V(H)$. Use $x_i$ as before and $w_A=a_A/\lambda$ for $|A|\ge2$. The objective multiplied by $\lambda$ is exactly $v_H\log n-h(V(H))$.

For $\phi\colon F\to H$ sample the image of each clique using the corresponding joint marginal of $X$, conditionally on the shared vertex if present. Each clique maps injectively. In the entropy chain rule the total is the sum of the clique entropies minus the singleton entropies at the gluings. Replacing $h$ by $h'$ decreases this sum weakly. The new sum equals $v_F\log n-\lambda M_\phi(F)$, since the difference between the sum of the singletons in a clique and its joint entropy under $h'$ is
$\sum_A a_A(|\phi(B)\cap A|-1)_+$. This proves feasibility and the desired universal inequality.

For sharpness use the same part masses as before. At a point of part $i$ give each $A\ni i$ an independent uniform label from $Q^{w_A}$ possibilities, with $Q$ chosen to clear denominators. Join parts only along edges of $H$, requiring equality of every shared label. For a fixed $\phi$ the probability of satisfying the label constraints factors along the clique gluings. At most one label per $A$ is fixed in the next clique, so the exponent at $A$ is exactly the one in $M_\phi(F)$. For the identity on $H$, asking all vertices in each $A$ to agree on its label suffices, at cost $(|A|-1)w_A$. The preceding sharpness argument now applies.
\end{proof}

\section{Joint tropicalizations, including counts}

\href{https://arxiv.org/abs/2108.06377}{Blekherman and Raymond} treated paths, and
\href{https://arxiv.org/pdf/2308.06242\#page=14}{Dasc\u{a}lu and Raymond} computed profiles of certain subdivided stars and proposed studying stars with longer branches. The following gives an extended formulation for any finite selection of those trees, without enumerating the facets.

\begin{corollary}\label{cor:blockprofiles}
For any finite family of block graphs, both the density and the number tropicalization are rational polyhedral cones. For forests they have polynomial-size extended formulations.
\end{corollary}

\begin{proof}
First use connected graphs $F_1,\ldots,F_s$ with at least one edge each. Consider the closure of the vectors $z_i=-\log_Q t(F_i,G)$ for $Q>1$ and positive counts. For each $H=F_i$ independently take a copy of the variables of Theorem~\ref{thm:blocklp}. Require
\[
 \sum_{a\in V(H)}x_a+\sum_A(|A|-1)w_A\le z_i,
 \qquad M_\phi(F_j)\ge z_j\quad(1\le j\le s,\ \phi\colon F_j\to H).
\]
Necessity follows from the entropy proof with $\lambda=\log Q$ and a uniform $H$-homomorphism. For sufficiency take rational data and combine the finitely many witness constructions in disjoint parts of fixed positive masses. Each connected $F_j$ must lie in one part. Every construction gives density $O(Q^{-z_j})$ for $F_j$ and its own construction gives at least a constant times $Q^{-z_j}$. These are finite step graphons with rational part sizes, realizable by finite simple graphs. Taking limits suffices since the projection of a rational polyhedral cone is rational polyhedral and its rational points are dense.

For numbers include $b=\log_Q |V(G)|$ and require also
\[
 x_a+\sum_{A\ni a} w_A\le b\qquad (a\in V(H)).
\]
Necessity follows from $h'(\{a\})=h(\{a\})$ and $a_{\{a\}}\ge0$. For rational data, use exactly $Q^{b-x_a}$ vertices in the part for $a$, distributing them equally over the label combinations. The displayed inequalities guarantee divisibility when $Q$ is a suitable power of two. Pad with isolates to order $KQ^b$ for a fixed sufficiently large integer $K$. The constant factor is negligible on the logarithmic scale even at $b=0$. The number coordinates are $v_{F_j}b-z_j$ in the limit.

For trees one may instead use Theorem~\ref{thm:forestlp} with objective $\sum_a x_a+\sum_e y_e$ on each tree $H$ and constraints $L_\phi(F_j)\ge z_j$. For numbers the additional bounds become $x_a+y_{ad}\le b$ for each oriented edge $ad$, necessary by nonnegativity of discrete conditional entropy. Give each part strings of length $m\max_{d\sim a}y_{ad}$ in the prefix construction. To encode the tree recursion linearly, introduce variables $d(u,i)$ and $p(w,i)$ with
\[
 d(u,i)\le x_i+\sum_{w\,\text{child of }u}p(w,i),
 \qquad p(w,i)\le y_{ia}+d(w,a)\quad(a\sim_H i).
\]
Require $d(\mathrm{root},i)\ge z_j$ for all $i$. Induction gives precisely the desired set of constraints after projection, since the maximal values are the recursive minima. Finally, for disconnected graphs add the coordinates of their connected components with multiplicities. An isolated vertex contributes zero for densities and $b$ for numbers.
\end{proof}

\section{A vertex-deletion formula for stars}
\label{sec:starformula}
Let $S_k=K_{1,k}$ for $k\ge1$. The forest programme simplifies considerably for stars. All the data needed are component orders after deleting a subset of vertices. In particular $k=2$ answers \href{https://arxiv.org/pdf/2506.12151\#page=16}{Problem 5 of Blekherman, Raymond, Razborov and Wei (BRRW)}. They use $P_2$ for the two-edge path and give the answer in Theorem 5.1(2) when vertex-disjoint paths of length at least two cover $H$.

\begin{theorem}\label{thm:starformula}
Let $H$ be a finite simple graph with at least one edge. For $m\ge1$ put
\[
 b_k(m)=\min\left\{\frac{m}{k+1},\,\frac{m-1}{k}\right\}.
\]
Writing $\mathcal C(G)$ for the set of components of $G$, we have
\[
 \boxed{\displaystyle
 \frac{1}{C(S_k,H)}
 =\min_{S\subseteq V(H)}
 \left(|S|+\sum_{B\in\mathcal C(H-S)}b_k(|B|)\right).}
\]
In particular if $i(G)$ is the number of isolated vertices and $j(G)$ the number of components which are single edges, then
\[
 \boxed{\displaystyle C(P_2,H)=
 \frac{6}{2|V(H)|-\max_{S\subseteq V(H)}
      (2i(H-S)+j(H-S)-4|S|)}.}
\]
\end{theorem}

For example $H=K_{1,h}$, $h\ge2$, gives $C(P_2,H)=1$. The two-vertex components matter even for connected $H$. If $H$ consists of $h\ge3$ two-edge arms meeting at their common end, deleting the centre gives $1+h/2$, whereas keeping every vertex gives $(2h+1)/3$. For $h>4$ the former is strictly smaller.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}

\foreach \delta in {0,6.2}{
\begin{scope}[xshift=\delta cm]
\foreach \a in {90,162,234,306,18}{
\ifdim\delta pt<2pt \draw[under] (0,0)--(\a:.86);\fi
\draw[main] (\a:.86) node[pt]{}--(\a:1.5) node[pt]{};}
\end{scope}}
\fill[warm] (0,0) circle (3.1pt);
\draw[under,->] (1.9,0)--(4.3,0) node[midway,above,tag]{delete centre};
\node[tag] at (0,-1.78){$b_2(11)=11/3$};
\node[tag] at (6.2,-1.78){$1+5b_2(2)=7/2$};

\end{tikzpicture}
\caption{Two candidate costs for the five-arm example. Deleting the orange vertex pays one unit but leaves five components of order two, each charged only one half.}
\end{figure}

\begin{proof}
By Theorem~\ref{thm:forestlp}, $1/C(S_k,H)$ is the minimum of
\[
 \sum_{v\in V(H)}x_v+\max_{J\text{ a forest in }H}
                  \sum_{e\in E(J)}y_e
\]
over nonnegative variables with
\[
 x_u+k(x_v+y_{uv})\ge1\qquad\text{for each oriented edge }uv.
 \tag{S}
\]
Indeed, the leaves of the star can all map to the same neighbour of its centre. Conversely, averaging (S) over their images gives every required constraint.

For the easy direction fix $S$. Give each vertex in $S$ cost $x_v=1$. In each component of $H-S$ of order at least $k+1$ give each vertex cost $1/(k+1)$. In each smaller component give each edge cost $y_e=1/k$. All remaining variables are zero. These choices satisfy (S), and the cost is the expression in the minimum since a spanning tree of a component of order $m$ uses $m-1$ edges.

For the converse put $a=1/(k+1)$ and start with any feasible $x,y$. Call vertices with $x_v<a$ low and all others high. Choose $T$ uniformly on $[a,1]$ and delete $S=\{v:x_v>T\}$. High vertices contribute at most their original costs in expectation if a deleted vertex pays $1$ and a surviving vertex pays $a$. In fact the expected charge to $v$ is
\[
 a+(1-a)\Pr(T<x_v)=\min\{1,x_v\}.
\]
For each component $B$ of the subgraph induced by the low vertices, let $m=|B|$, $z_v=a-x_v$ on $B$, and $z=\min_{v\in B}z_v$. Choose a spanning tree of $B$ rooted at a vertex attaining $z$. For a parent $u$ and child $v$, inequality (S) gives $y_{uv}\ge z_v+z_u/k$. Summing on the tree gives
\[
 \sum_{v\in B} x_v+\sum_{e\text{ in the tree}}y_e
 \ge ma-\frac{k+1-m}{k}z.
\]
Thus $m\ge k+1$ causes no deficit. For $m\le k$, let $y_*$ be the largest cost of an edge from $B$ to a high vertex, or zero if none exists. Include one such maximizing edge when available. All the chosen edges together form a forest, since each low component attaches to at most one high vertex and there are no chosen high--high edges.

If all high neighbours of $B$ are deleted, the component survives on its own and its cost drops from $ma$ to $b_k(m)$. The saving is
\[
 ma-b_k(m)=\frac{k+1-m}{k(k+1)}.
\]
For every high neighbour $u$ joined to $v\in B$, (S) implies
$x_u\ge a+k(z_v-y_{uv})\ge a+k(z-y_*)$.
Using the \emph{same} threshold at every vertex, the probability that all these neighbours disappear is at least $(k+1)(z-y_*)_+$, also valid if there are none. The expected saving plus $y_*$ is therefore at least $(k+1-m)z/k$. This pays the deficit. Every other surviving component costs at most $a$ per vertex, including those formed by merging several low components through high vertices.

The expected value of the deletion expression is at most the feasible objective. Some $S$ realizes at most that expectation. Substituting $b_2(1)=0$, $b_2(2)=1/2$ and $b_2(m)=m/3$ for $m\ge3$ yields the second formula.
\end{proof}

For $k=1$ this is the fractional matching formula of BRRW Theorem 5.1(3), in the form of the fractional Berge--Tutte formula.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{5pt}
\bibitem{2305.16542} Natalie Behague, Gabriel Crudele, Jonathan A. Noel, Lina M. Simbaqueba, \emph{Sidorenko-Type Inequalities for Pairs of Trees}. \arx{2305.16542} (2023).
\bibitem{2108.06377} Grigoriy Blekherman, Annie Raymond, \emph{A Path Forward: Tropicalization in Extremal Combinatorics}. \arx{2108.06377} (2021).
\bibitem{2506.12151} Grigoriy Blekherman, Annie Raymond, Alexander Razborov, Fan Wei, \emph{On Domination Exponents for Pairs of Graphs}. \arx{2506.12151} (2025).
\bibitem{2308.06242} Maria Dascălu, Annie Raymond, \emph{Tropicalizing the Graph Profile of Some Almost-Stars}. \arx{2308.06242} (2023).
\bibitem{1906.09727} Mahmoud Abo Khamis, Phokion G. Kolaitis, Hung Q. Ngo, Dan Suciu, \emph{Bag Query Containment and Information Theory}. \arx{1906.09727} (2019).
\bibitem{1004.2485} Swastik Kopparty, Benjamin Rossman, \emph{The Homomorphism Domination Exponent}. \arx{1004.2485} (2010).
\bibitem{Kruskal} J. B. Kruskal, Jr., \emph{On the shortest spanning subtree of a graph and the traveling salesman problem}. Proc. Amer. Math. Soc. \textbf{7} (1956), 48--50.
\bibitem{pnp-P000085} \projectref{P000085}{Biclique domination and random intersection graphs}{}
\bibitem{pnp-P000077} \projectref{P000077}{Height and width of the Sidorenko order on trees}{}
\end{thebibliography}
\end{document}